\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,graphicx,xcolor,microtype}
\usepackage[margin=27mm,top=27mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage{fancyhdr,array,tikz}
\definecolor{deep}{HTML}{103947}
\definecolor{sea}{HTML}{006760}
\definecolor{rust}{HTML}{A84428}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,
 pdfauthor={Enyan Li},
 pdfkeywords={Cellular automata, lattice growth, Sardine Cellular Automata, finite defects, stripe patterns},
 pdftitle={Sardines on a Lattice IV - The Geometry of a Shoal}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\Z}{\mathbb Z}

\newcommand{\w}[1]{\mathtt{#1}}
\newcommand{\ph}{\varphi}
\newcommand{\N}{\mathcal N}

\newcommand{\project}{\href{https://github.com/williamarendt/sardines-on-a-lattice}{\texttt{github.com/williamarendt/sardines-on-a-lattice}}}
\newcommand{\subhead}[1]{\par\medskip\noindent{\sffamily\bfseries\color{sea}#1}\par\nobreak\smallskip\noindent\ignorespaces}

\definecolor{sand}{HTML}{F3EBDD}

\newcommand{\front}[1]{\textcolor{rust}{\bfseries #1}}

\newcommand{\bdir}[1]{\mathsf{#1}}
\newcommand{\symd}{\mathbin{\triangle}}

\newcommand{\phit}[1]{\varphi(#1)}

\newcommand{\Rc}{\mathcal R}
\newcommand{\Tc}{\mathcal T}
\newcommand{\X}{\mathcal X}
\begin{document}
\thispagestyle{plain}
\noindent{\color{rust}\sffamily\small\bfseries SARDINE CELLULAR AUTOMATA\quad / \quad PAPER IV}\par
\vspace{7pt}
\noindent{\color{deep}\fontsize{30}{35}\selectfont\bfseries Sardines on a Lattice IV\par}
\noindent{\color{deep}\Large The Geometry of a Shoal\par}
\vspace{9pt}
\noindent{\sffamily\large\bfseries Enyan Li}\par
\nobreak\vspace{1.5pt}
\noindent{\small\sffamily East China Normal University, Shanghai\quad
\href{mailto:lienyan6@gmail.com}{lienyan6@gmail.com}}\par
\smallskip\noindent{\color{sea}\rule{\linewidth}{0.7pt}}
\begin{abstract}
Two cellular automata produce exactly the same upper edge from every finite nonempty set of holes. How far apart can the pictures be? For rules 3240 and 3234, which exchange two entries, we exhibit a growing triangle on which every site disagrees at every tick from tick eleven onwards. Its area is $2t^2/3+O(t)$. Each picture has alternating occupied and empty columns there, with opposite phases. This proves quadratic growth from a single hole for rule 3240 and gives the exact width of its striped region across the central half of the box. Among 5,040 square classes, 864 grow a straight edge from one hole, 36 extend every interval and twelve obey the full edge law of rule 3240. Four initial holes cannot distinguish the three resulting edge laws. Five suffice in one tick.
\end{abstract}
\begingroup\small
\noindent{\sffamily\bfseries\color{sea}Research process}\enspace
Enyan Li proposed the model, set the research questions and directed the investigation. ChatGPT 6.3 Astra contributed to the proofs, computations, figures and writing.
\par\endgroup

\section{Two pictures, one edge}
After 384 ticks the two pictures contain 408,596 and 408,399 holes. Counting tells us that the difference is 197. Comparing the pictures cell by cell gives \textbf{248,481} disagreements. The first clue is visible much earlier.
\begin{figure}[h]
\centering
\includegraphics[width=\linewidth]{opening.pdf}
\caption{One hole at the origin, 64 ticks later. Dark cells are occupied. On the right, rust and green mark holes unique to 3240 and 3234 respectively. Inside the outlined triangle the two pictures disagree everywhere.}\label{fig:opening}
\end{figure}

\noindent{\small\sffamily\color{sea}\textbf{Code and experiments}\quad\project}\par
\clearpage
\linespread{1.07}\selectfont
\subsection{The experiment}
Rows $r$ increase southwards and columns $c$ eastwards. Put $Q=\{-1,0,1\}^2$ and $\N=Q\setminus\{(0,0)\}$. A table $\ph$ assigns the eight positive neighbour counts bijectively to the eight compass directions in $\N$. Set $\ph(0)=(0,0)$. For the occupied set $S$, write $n(x)=|(x+\N)\cap S|$. One synchronous update gives
\begin{equation}\label{eq:update}
 F_\ph(S)=\{x+\ph(n(x)):x\in S\}\cup\{x\notin S:n(x)=0\}.
\end{equation}
Signals arriving together merge. An isolated occupied cell stays put. An empty cell with no occupied neighbours becomes occupied. A target therefore depends on the $5\times5$ square centred on it.

Let $H_t=\Z^2\setminus S_t$ be the holes at tick $t$. We start with a finite nonempty $H_0$. The \emph{upper edge} consists of the least row index in $H_t$ and the set of all hole columns on that row. Most of our pictures start with $H_0=\{(0,0)\}$. Integer intervals include both endpoints.

\subsection{The three tables}
An inverse word lists the counts assigned to N, NE, E, SE, S, SW, W, NW in this order. A common rotation or reflection of the lattice and the table preserves the dynamics. The action on tables is free. The catalogue in Paper I \cite{I} ranks the least inverse words in lexicographic order, starting at one. Thus there are $8!/8=5040$ classes. We use the following representatives.
\begin{center}
\small
\begin{tabular}{@{}rlcccccccc@{}}
\toprule
Class & Inverse word & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8\\
\midrule
3240 & $\w{21876543}$ & NE & N & NW & W & SW & S & SE & E\\
3234 & $\w{21875643}$ & NE & N & NW & W & \front{S} & \front{SW} & SE & E\\
720 & $\w{12876543}$ & \front{N} & \front{NE} & NW & W & SW & S & SE & E\\
\bottomrule
\end{tabular}
\end{center}
The two swaps play different roles. Counts five and six set the phase of a family of vertical stripes. Count two decides what happens to a fully formed stripe.

\subsection{From counts to geometry}
Paper I proved linear growth of the top row and asked whether a single hole produces quadratically many holes in total. Paper III \cite{III} showed that the first nine single-hole counts identify the class. Here even the entire history of one edge can leave twelve possibilities.

Growth from simple seeds is a classical question for planar cellular automata \cite{PW,GG}. For our rule holes can disappear, and changing a table entry can reverse the pattern on a whole sector. We prove statements about individual cells in specified regions. The limiting shape and the limiting density of the whole picture are separate questions.

The proof has two parts. A direct argument in Section~\ref{sec:small} settles the order of growth. A finite induction in Section~\ref{sec:certificate} extends the region of disagreement to one sixth of the box in the limit. It also finds exactly where the stripes first fail across the middle half of the picture. For rules 720 and 3240 the same geometry leads to a different question in Section~\ref{sec:checks}. Can the two pictures agree everywhere on a triangle of comparable size?
\clearpage

\section{Three meanings of a straight edge}\label{sec:three}
Choose an orientation once for each table. When the current highest row of holes is $r_0$, let $A,B$ denote the hole columns on rows $r_0,r_0+1$. Write $A'$ for the new top set. For sets of integers, $A+[0,2]$ denotes the union of the three translates of $A$.
\begin{theorem}\label{th:counts}
The following requirements, in order of increasing strength, select the indicated numbers of square classes.
\begin{center}
\normalfont\small
\begin{tabular}{@{}rp{.83\linewidth}@{}}
\toprule
Classes & Requirement in the chosen orientation\\
\midrule
864 & From a single hole at the origin, the top row is $-t$ with columns $[0,2t]$ at every tick.\\
36 & Whenever $A$ is an interval, the top moves up one row and $A'=A+[0,2]$, for every finite choice of holes beneath it.\\
12 & For all finite nonempty hole sets, the top moves up one row and obeys the full rule of Paper I, Lemma 5.1, given in \eqref{eq:law} below with $\delta=-1$.\\
\bottomrule
\end{tabular}
\end{center}
For the first requirement it suffices to check ticks one and two.
\end{theorem}

\subsection{Two ticks decide the single-hole test}
Let $v=\phit8$ and $u=\phit7$. Outside $H_t+Q$ all sources send in direction $v$. Consequently
\begin{equation}\label{eq:box}
 H_{t+1}\subseteq H_t+v+Q,\qquad
 H_1=(Q+v)\setminus(\N+u)\quad\text{for one initial hole}.
\end{equation}
At tick one, columns 0 and 2 in row $-1$ force $v$ to point east or northeast. In the latter case covering all three sites of row $-2$ would require $u=v$. Hence $v=\bdir E$. Keeping row $-1$ empty over $[0,2]$ requires and suffices that $u$ point downwards.

For the next update, the sources at $(-2,1)$ and $(-2,2)$ have counts five and six. Neither may send west. If $u\ne\bdir{SE}$, then $(0,2)$ is a hole at tick one, so $(-1,3)$ has count six. An upward signal there would hit the required row. We have proved the additional conditions
\begin{equation}\label{eq:single}
 \phit5,\phit6\ne\bdir W,\qquad
 u=\bdir{SE}\ \ \text{or}\ \ \phit6\in\{\bdir{SE},\bdir S,\bdir{SW}\}.
\end{equation}
The first tick alone leaves $3\cdot6!=2160$ classes.

\subhead{Why the first picture is insufficient}
Exchange counts four and five in rule 3240. The resulting rule 3238 has inverse word $\w{21876453}$. Both rules leave the same four holes at tick one,
\[
 (-1,0),\quad(-1,1),\quad(-1,2),\quad(1,1).
\]
Now the occupied source $(-2,1)$ sees the three holes below it. Rule 3240 sends its signal southwest, whereas 3238 sends it west to $(-2,0)$. At tick two the two top sets are $[0,4]$ and $[1,4]$. The missing endpoint already rules out 3238.
\clearpage
\subsection{Why no later tick matters}
Suppose the single-hole top at tick $t$ is $\{-t\}\times[0,2t]$. By \eqref{eq:box}, all holes lie in
\[
 \mathcal B_t=[-t,t]\times[0,2t].
\]
Consider the new top row $-t-1$. Sources above it send east. On the new row, any western source that could fill the desired interval by sending east has count five, six or seven. There is also no westward arrival by \eqref{eq:single} and the direction of $u$.

An upward arrival would have to come from the old top row. Its occupied sites immediately outside the two ends of the interval have count six or seven. Sites farther out have count eight. When $\phit6$ points downwards, we are done. Otherwise $u=\bdir{SE}$. In this case carry along the assertion that the two sites just below the endpoints of the old top are occupied. It holds at time zero. It makes both outside counts seven, and is renewed by the two count-seven sources on row $-t-1$ in columns $-1,2t+1$, which send southeast. This proves sufficiency for every $t$.

With $u=\bdir{SE}$ there are five choices for $\phit6$ and four for $\phit5$. In the other two cases there are two and four choices respectively. The number of tables is
\[
 (5\cdot4+2\cdot2\cdot4)\,4!=864.
\]
The only nonidentity symmetry fixing east exchanges the upper and lower halves. It would turn the downward direction $u$ into an upward one. It cannot relate two of these tables. Thus the count is already a count of classes.

\subsection{Allowing arbitrary holes under an interval}
The interval requirement includes the first tick of the single-hole test, so again $v=\bdir E$. Translate the old top to row zero. Take $A=\{0\}$ and vary the holes in row one at columns 0, 1 and 2. The source $(0,1)$ can have any count from four to seven. Every upward direction from that source hits the proposed top. Thus the upward counts must be exactly 1, 2 and 3.

Next use $A=[0,m-1]$ for $m=1,2,3$. The source $(-1,1)$ has count $8-m$ and cannot send west. This forces $\phit4=\bdir W$. In summary the entire table has the form
\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
Count & $1,2,3$ & $4$ & $5,6,7$ & $8$\\
\midrule
Directions & N, NE, NW & W & SE, S, SW & E\\
\bottomrule
\end{tabular}
\end{center}
Each triple can be permuted independently. The next calculation proves sufficiency and explains why these $3!3!=36$ classes fall into three equal groups.
\clearpage

\section{The second row gets one chance}\label{sec:edge}
For the 36 tables just obtained, write $\delta$ for the column displacement of $\phit3$. Define
\[
 G(A,B)=\{p:p-1,p+1\in A,\ p\notin A,\ [p-1,p+1]\subseteq B\}.
\]
\begin{lemma}\label{lem:gap}
The top moves up one row, and its new set of columns is
\begin{equation}\label{eq:law}
 A'=(A+[0,2])\setminus\bigl(G(A,B)+\delta\bigr).
\end{equation}
\end{lemma}
\begin{proof}
A target immediately above the old top loses its usual arrival from the west exactly on $A+[0,2]$. In that case the source has count five, six or seven and turns down. There is no westward arrival or birth on that row. Sources above it send east. An occupied source on the old top has at least three occupied neighbours above it, so only count three can send upwards. This requires both horizontal neighbours and all three sites below it to be empty. Such a source fills column $p+\delta$. The candidate $\max A+2$ always survives, and \eqref{eq:box} excludes holes higher up.
\end{proof}
When $A$ is an interval, $G$ is empty. The example below distinguishes all three laws. Fixing $\delta$ leaves $2!3!=12$ choices, completing Theorem~\ref{th:counts} and the converse to Corollary 5.3 of Paper I.
\begin{figure}[h]
\centering\includegraphics[width=.94\linewidth]{five.pdf}
\caption{Five initial holes in two rows. The last three panels show the new top row. Rust marks the only candidate filled from below.}\label{fig:five}
\end{figure}

\begin{theorem}\label{th:once}
For every one of the 36 classes and every finite nonempty initial set of holes,
\begin{equation}\label{eq:once}
 A_t=A_1+[0,2(t-1)]\qquad(t\ge1).
\end{equation}
Four or fewer initial holes yield identical upper edges forever across the 36 tables. Five holes distinguish the three laws in one tick.
\end{theorem}
\begin{proof}
If $p+1\in A_{t+1}$, the source immediately to its west at tick $t$ was above the old top. It cannot have had count eight. It therefore sent downwards, leaving an occupied site among columns $p-1,p,p+1$ in the new second row. This rules out $p\in G(A_{t+1},B_{t+1})$. Thus $G$ can intervene only on the first update. It needs five holes, and $A=\{-1,1\}$, $B=\{-1,0,1\}$ attain that bound.
\end{proof}
There is also an exact time at which the edge becomes one interval. Let $g$ be the largest distance between consecutive elements of $A_1$, or zero for a singleton. The intervals in \eqref{eq:once} cover the intervening gaps precisely when $2t-1\ge g$. From then on the edge remains an interval.
\clearpage
\section{Two rules with opposite interiors}\label{sec:two}
Index the pair by $p=0,1$, with $P_0=3240$ and $P_1=3234$. Write $H_t^{(p)}$ for their holes and
\[
 D_t=|H_t^{(0)}\symd H_t^{(1)}|.
\]
Both have the same upper edge from \emph{every} finite set of holes. From now on we start with a single hole. In $\mathcal B_t$ use three distances
\begin{equation}\label{eq:coord}
 j=2t-c,\qquad k=t-r,\qquad i=t+r.
\end{equation}
They measure distance from the right, bottom and top edges respectively, and $i+k=2t$. The column $j$ has the same parity as the absolute column $c$.

\begin{theorem}[Opposite stripes]\label{th:main}
For every $t\ge11$, put
\begin{equation}\label{eq:region}
 \Rc_t=\{(r,c)\in\mathcal B_t:j\ge2,\quad i\ge j+4,\quad k\ge 2j\}.
\end{equation}
In this region $P_p$ has a hole exactly when $j\equiv p\pmod 2$. In particular
\[
 \liminf_{t\to\infty}\frac{D_t}{(2t+1)^2}\ge\frac16,\qquad
 \liminf_{t\to\infty}\frac{|H_t^{(p)}|}{(2t+1)^2}\ge\frac1{12}.
\]
\end{theorem}

\begin{figure}[h]
\centering\includegraphics[width=.98\linewidth]{sector.pdf}
\caption{The outlined region is $\Rc_t$. On the right, the smaller triangle has a direct proof. A finite local calculation extends it to the outer triangle and resolves a few more sites along its lower boundary.}\label{fig:sector}
\end{figure}

For each $2\le j\le\lfloor(2t-4)/3\rfloor$ there are $2t-3j-3$ sites of $\Rc_t$ in the column. Summing gives $2t^2/3+O(t)$ sites. The two parity sums differ by only $O(t)$. This proves both inequalities once the stripe assertion is established. We first give a direct argument for a smaller sector that already proves quadratic growth.

\clearpage
\section{A direct proof of quadratic growth}\label{sec:small}
The right edge of the box moves two cells east at each tick. A signal moving east, vertically or west therefore increases its distance $j$ by one, two or three respectively. The same change by two applies to a birth or a stay. This leaves only three possible source columns for any target.

\begin{lemma}[The two outer columns]\label{lem:outside}
For 3240, 3234 and 720, column $j=0$ has just one hole, at $r=-t$. For $t\ge2$, the holes of column $j=1$ are exactly $[-t,t-1]$ in row coordinates.
\end{lemma}
\begin{proof}
Initially the first assertion holds. In the old frame, column $-1$ is occupied. Its sources at rows $-t-1,-t,-t+1$ have count seven and send southeast. The others have count eight and send east. They fill the new column zero except for the known top hole.

At tick two the holes of column one are in rows $-2,-1,0,1$ by direct update. Suppose the assertion holds at tick $t\ge2$. The new column one can receive only from old column zero, since columns $-1,-2$ send east or southeast. Each occupied source in column zero has three occupied neighbours to its east. Its only possible signals into the new column one are east at eight or southeast at seven.

For a target row $r\in[-t-1,t]$, a source at $r$ sees at least one hole in column one. A source at $s=r-1$ cannot send southeast either. At $s=-t-2$ it has count eight, at $-t-1$ it sees both top holes, and at $-t$ it is a hole. From $-t+1$ through $t-1$ it sees at least two holes in column one. Finally row $t$ of column zero sees precisely one hole and fills row $t+1$ of the new column one.
\end{proof}

\begin{proposition}\label{prop:small}
The stripe assertion of Theorem~\ref{th:main} holds in
$\Tc_t=\{j\ge2,\ |r|+3j\le t\}$ for all $t$. Thus for both rules $|H_t^{(p)}|=\Theta(t^2)$.
\end{proposition}
\begin{proof}
At a target in $\Tc_{t+1}$, every old site with $2\le j'\le j-1$ and $|r'-r|\le2$ lies in $\Tc_t$, since
$|r'|+3j'\le |r|+2+3(j-1)\le t$.
On the same rows the outer columns zero and one are occupied and empty respectively. In this window column zero has count five. It seeds column three for 3240 and column two for 3234. In the other of these two columns there is no arrival. Indeed, for column two the other sources are empty or exterior. For column three under 3234, column two cannot send eastwards by the count argument below, and column one has occupied neighbours.

For $j\ge4$ a required full column receives from $j-2$, whose sources have just their two vertical neighbours and send north. For a required empty column, $j-2$ is empty with an occupied neighbour, and $j-3$ is empty or sends north. Column $j-1$ has two vertical neighbours, three vacancies to its east and arbitrary sites to its west. Counts two through five never send eastwards. This proves the induction. For completeness, column $j$ contributes $2(t-3j)+1$ sites for $2\le j\le\lfloor t/3\rfloor$. The even and odd column sums are each $t^2/6+O(t)$. The containing box supplies the matching quadratic upper bound.
\end{proof}
\clearpage
\section{The lower boundary of the stripes}\label{sec:certificate}
To push the two sides of the triangle outwards, we keep track of the first departures from alternation. Move four columns farther from the right edge and the same short pattern reappears eight rows higher. The following tables describe precisely the portion needed for the proof. A bit is one for an occupied site. A question mark leaves a site unrestricted.
\begin{figure}[h]
\centering\includegraphics[width=\linewidth]{boundary.pdf}
\caption{Lower right portions at tick 64, in coordinates $(k,j)$. Both axes increase away from the lower right corner. Gold marks the last wrong bit before the central stripes in selected columns.}\label{fig:boundary}
\end{figure}
\subsection{The proposed partial pictures}
For $t\ge11$, give each $P_p$ a partial picture $M_p(j,k,i)$. Outside the box set the bit to one. In columns zero and one use Lemma~\ref{lem:outside}. For $j\ge2$ set
\[
 y=i-j-4,\qquad z=k-2j,\qquad m=(j-p)\bmod4.
\]
Leave every site with $y<0$ unrestricted. For $y\ge0$ use the following short words when $2\le j<8+p$. Read from $k=0$ upwards, repeating the last digit forever.
\begin{center}
\begin{tabular}{@{}rccccccc@{}}
\toprule
& $j=2$ & 3 & 4 & 5 & 6 & 7 & 8 \\
\midrule
$P_0$&$\w{010}$&$\w{101}$&$\w0$&$\w{0001}$&$\w{0100010}$&$\w{0000000001}$& see below \\
$P_1$&$\w{001}$&$\w{110}$&$\w{00001}$&$\w{00010}$&$\w{010001}$&$\w{000000010}$&$\w{001000000001}$\\
\bottomrule
\end{tabular}
\end{center}
For $j\ge8+p$ the two tables use one common profile, displaced by one residue. Leave $z<L_m$ unrestricted. For $z\ge L_m$ use the indicated ones and set the other bits to zero, subject to the exceptions on the following page.
\begin{center}
\begin{tabular}{@{}crll@{}}
\toprule
$m$ & $L_m$ & Occupied offsets $z$ & Last offset with wrong phase\\
\midrule
0 & $-11$ & $-10,-9,-8$ & $-8$\\
1 & $-11$ & $-11$ or $z\ge-7$ & $-8$\\
2 & $-11$ & $-7$ & $-7$\\
3 & $-12$ & $-12$ or $z\ge-5$ & $-6$\\
\bottomrule
\end{tabular}
\end{center}
\clearpage
\subsection{The corner where the two sides meet}
At the following triples $(j\bmod4,z,y)$ also leave the bit unrestricted. The first entry here is the original residue of $j$, before subtracting $p$.
\begin{align*}
 \X_0={}&\{(1,-9,0),(3,-9,0),(3,-7,0)\},\\
 \X_1={}&\{(0,-10,0),(0,-9,1),(0,-8,0),(0,-6,0),\\
 &\phantom{\{}(1,-11,0),(1,-11,2),(2,-10,0),(2,-8,0),\\
 &\phantom{\{}(3,-11,0),(3,-7,0)\}.
\end{align*}
None of these omissions meets $\Rc_t$. The short words and the common profile both give the desired stripe phase wherever $y,z\ge0$.

\begin{lemma}[A finite induction]\label{lem:cert}
For both $p$, every specified bit of $M_p$ agrees with the actual configuration at every tick $t\ge11$.
\end{lemma}
\begin{proof}
Compute the first eleven steps by \eqref{eq:update} and check the prescribed bits in the $23\times23$ box. For the induction, take a specified target at the new tick $T\ge12$. Exterior sites and the two outer columns are already settled. For any offset $(a,b)\in[-2,2]^2$ in absolute row and column coordinates, the old input is
\begin{equation}\label{eq:patch}
 q(a,b)=M_p(j-2-b,\ k-1-a,\ i-1+a).
\end{equation}
It suffices to check the specified targets in the following finite list.
\begin{equation}\label{eq:finite}
 2\le j\le16,\quad 0\le k\le49,\quad j+4\le i\le j+32,\qquad
 k+i\ge24,\quad k+i\equiv0\pmod2.
\end{equation}
Here is why the list is exhaustive.

\smallskip\noindent
\textbf{Large $j$.} If $j>16$, subtract a multiple of $(4,8,4)$ from $(j,k,i)$ to bring $j$ into $[13,16]$. This preserves the residues and both $y$ and $z$, at the target and at every input. All input columns are at least 9 after reduction. The reduced target has $k\ge 2j-12\ge14$ and $i\ge j+4$, so it and the inputs remain inside their vertical bounds. The reduced time $(k+i)/2$ is integral and still at least 12. Neither the target nor any input crosses the left edge, since $i\ge j+4$, $i'\ge i-3$ and $j'\le j$ for all inputs.

\smallskip\noindent
\textbf{Large $k$ or $i$.} After the first reduction replace $k>49$ by 48 or 49 of the same parity. All input heights then satisfy $k'\ge45$, beyond the short words and in the constant tail for every residue. Similarly replace $i>j+32$ by $j+31$ or $j+32$ of the same parity. All affected $y$ values stay above the corner exceptions. Either replacement preserves $i+k\ge24$. These reductions preserve the target bit and all 25 entries of \eqref{eq:patch}, including question marks.
\clearpage
\subhead{Checking one window}
For each distinct $q$, replace the question marks independently by zeros and ones. In each completion write $n_q(x)=\sum_{u\in\N}q(x+u)$. The output test is
\[
 [n_q(0)=0]\quad\lor\quad
 \bigvee_{d=1}^8\bigl(q(-\ph(d))=1\ \land\ n_q(-\ph(d))=d\bigr).
\]
This permits every independent choice of the unknown bits, including choices that might never occur on an orbit. Repeated windows must require the same output. The complete counts are
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Check & 3240 & 3234\\
\midrule
Actual holes at tick 11 & 341 & 323\\
Prescribed zeros / ones at tick 11 & 82 / 59 & 81 / 65\\
Required zero targets in \eqref{eq:finite} & 4847 & 4439\\
Required one targets in \eqref{eq:finite} & 3974 & 4420\\
Distinct partial windows & 131 & 141\\
Completions summed over windows & 4658 & 8386\\
Incorrect outputs & 0 & 0\\
\bottomrule
\end{tabular}
\end{center}
The procedure just given reproduces the calculation from the tables alone. The program \texttt{certificate.py} also checks each target using intervals of possible counts for individual sources. Both checks succeed. This proves the lemma and hence Theorem~\ref{th:main}.
\end{proof}

\subsection{An exact width across the middle of the picture}
Let $W_p(t)$ be the largest column index $w\le 2t$ such that columns $2\le j\le w$ have the prescribed alternating phase at every row with $|r|\le t/2$. Allow $w=1$ if necessary. Put $h=\lceil t/2\rceil$ and $(a_0,a_1,a_2,a_3)=(8,8,7,6)$.

\begin{theorem}\label{th:width}
For $t\ge48$,
\[
 W_p(t)=\min\{j\ge8+p:2j-a_{(j-p)\bmod4}\ge h\}-1.
\]
In particular $W_p(t)=t/4+O(1)$ and $W_p(t+16)=W_p(t)+4$.
\end{theorem}
\begin{proof}
Write $J$ for the minimum. We have $J\le\lceil(h+8)/2\rceil$. Hence throughout the band, up to column $J$, $i\ge h\ge J+7$, so the corner exceptions do not apply. The short words have already reached their tails at $k\ge h$. For the other columns the last incorrect bit occurs at $k=2j-a_m$. All earlier columns have this bit below the band. At $J$ it lies between $h$ and $h+3$, inside the band. Finally increasing $t$ by 16 increases $h$ by eight and translates the first failing column by four.
\end{proof}
For instance, take $t=64$ in Figure~\ref{fig:boundary}. The lower edge of the band is $k=32$. For 3240 the first failure is at $(j,k)=(19,32)$. For 3234 column 19 has its last wrong bit at $k=31$, just outside the band. The first failure is at $(20,34)$. Thus $W_0(64)=18$ and $W_1(64)=19$.
\clearpage
\section{What one more row reveals}\label{sec:second}
Paper I compared 3240 with 720, which exchange the destinations for counts one and two. From one hole their first three pictures coincide, with 4, 13 and 26 holes. At tick four they differ at four sites, though their totals differ by two. How close to the common edge can a disagreement persist?

\begin{proposition}\label{prop:parity}
For $t\ge3$ the holes one row below the top, listed in absolute column coordinates, are
\begin{center}
\normalfont
\begin{tabular}{@{}lcc@{}}
\toprule
& Odd $t$ & Even $t$\\
\midrule
720 & $\{2t-3,2t-1\}$ & $\{2t-3,2t-1\}$\\
3240 & $\{2t-3,2t-1\}$ & $\{2t-1\}$\\
\bottomrule
\end{tabular}
\end{center}
\end{proposition}
\begin{proof}
During the update to tick $t$, consider the sources on the new top row. Those in columns $1$ through $2t-3$ have count five and send southwest. Those at $0,2t-2$ have count six and send south. Those at $-1,2t-1$ have count seven and send southeast. These signals fill the second row in the box except possibly at $j=1,3$. Lemma~\ref{lem:outside} gives a hole at $j=1$.

Write positions as $(i,j)$, so an input source sent by $(a,b)$ arrives at $(i+1+a,j+2-b)$. Let $x_t$ be the occupancy bit at $(1,3)$. We show that
\[
 x_{t+1}=x_t\quad\text{for 720},\qquad x_{t+1}=1-x_t\quad\text{for 3240}.
\]
At every tick $t\ge3$, $(2,3)$ is occupied and $(2,2)$ is empty. Indeed, one tick earlier $(1,0)$ has count four, so it sends west to $(2,3)$. For $(2,2)$ the possible sources in column one are holes at heights $i=0,1,2$. Column zero cannot fill it vertically, since $(0,0)$ is empty and $(2,0)$ has at least three neighbours. The exterior cannot send west.

For the next bit at $(1,3)$, the only possible arrival comes from $(1,2)$ travelling northeast. To see this, the sources on the row above the old top in columns $2,1,0$ have counts $5,5,6$ and miss. The old top consists of holes, with occupied neighbours above. Of the sources in the old second row, $(1,1)$ is a hole and $(1,0)$ sends west. The remaining source $(1,2)$ is occupied. Its neighbourhood, read from west to east, is
\[
\begin{array}{c|ccc}
 &j=3 & j=2 & j=1\\ \hline
 i=0&0&0&0\\
 i=1&x_t&\boxed{1}&0\\
 i=2&1&0&0
\end{array}
\]
The boxed source has count $1+x_t$. Under 720 it sends northeast if $x_t=1$, and under 3240 if $x_t=0$. Directly $x_3=0$ in both rules. This gives the two recurrences and the stated sets.
\end{proof}
\clearpage

\subsection{How far apart can the interiors be?}
Put $E_t=|H_t^{720}\symd H_t^{3240}|$, now writing the catalogue numbers as superscripts. On an infinite pattern of occupied odd columns and empty even columns, every occupied source has count two. Rule 3240 sends north and keeps the pattern. Rule 720 sends northeast and swaps its two phases.

\begin{proposition}\label{prop:two}
The two consecutive pictures satisfy
\[
 \liminf_{t\to\infty}\frac{\max(E_t,E_{t+1})}{t^2}\ge\frac1{21}.
\]
The same bound holds with 720 replaced by any of the six tables of Section~\ref{sec:edge} with $\delta=-1$ and $\phit2=\bdir{NE}$.
\end{proposition}
\begin{proof}
Take even-column targets $x$ whose $5\times5$ input squares lie in $\Rc_t$. There are $t^2/3+O(t)$ such targets because trimming a fixed-width boundary costs $O(t)$ cells. Each will be empty under 3240. Look at the $3\times3$ square around the southwest source of $x$. If both rules agree on that square, the other rule sends a signal northeast to $x$ and creates a difference at tick $t+1$.

Otherwise charge $x$ to an existing difference in the smaller square. The possible centres are in odd columns. A single difference lies in at most six such squares, since there are at most two odd columns and three rows for their centres. Hence $6E_t+E_{t+1}\ge t^2/3+O(t)$. The claim follows.
\end{proof}
In particular the accumulated number of disagreements through tick $T$ is $\Theta(T^3)$. Sum the lower bound over disjoint pairs of consecutive ticks and use the box for the upper bound.

\begin{figure}[h]
\centering\includegraphics[width=\linewidth]{common.pdf}
\caption{The original comparison at tick 64. Rust marks holes unique to 3240 and green those unique to 720. The lower triangle, outlined in gold, suggests the agreement question on the next page.}\label{fig:common}
\end{figure}
Here the lower bound concerns two successive times. For 3234 and 3240, Theorem~\ref{th:main} gives a fixed triangle of disagreement in every sufficiently late picture.

\clearpage

\section{Where two pictures still agree}\label{sec:checks}
In Figure~\ref{fig:common} much of the lower part is blank. The first guess, $5\le c<2r$ with $r\le t$, works at tick 64 but already fails at tick 14 at $(3,5)$. At tick 384 there are 2275 differences in that region. A smaller triangle survives every test we have made.

\begin{center}
\color{deep}\large
$\displaystyle \mathcal A_t=\{(r,c): t\le c < 2r,\quad r\le t\}.$
\end{center}
\noindent
\textbf{Conjecture.} For 720 and 3240, starting with a single hole, the two pictures agree at every site of $\mathcal A_t$ for every $t$.

\smallskip
In the moving coordinates of \eqref{eq:coord}, this is $0\le2k<j\le t$. At tick $t$ the triangle has $\lfloor(t+1)^2/4\rfloor$ sites. We checked all 302,875,264 site-time pairs from tick one through tick 1536. For a test to time $T$ we store the rightmost columns $0\le j\le T$. By \eqref{eq:patch} no site in this prefix reads a larger column. At negative $j$ and outside the vertical range the lattice remains occupied. The cutoff is therefore exact. The finite run leaves the conjecture open.

\subsection{The six swaps of counts one and two}
For each of the twelve tables with $\delta=-1$, the inverse word is $12$ or $21$, then $8$, a permutation of $567$, and $43$. Pair tables with the same suffix. The first difference below is a difference of sets. The last four columns all refer to tick 384.
\begin{center}
\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Pair & First tick & Holes, first & Holes, second & Net gap & Differing sites\\
\midrule
666, 3186 &3&429,808&427,928&1,880&229,230\\
672, 3192 &3&431,641&428,622&3,019&222,541\\
690, 3210 &3&395,996&398,357&2,361&215,875\\
696, 3216 &2&417,434&412,360&5,074&225,006\\
714, 3234 &3&436,644&408,399&28,245&192,847\\
720, 3240 &4&437,230&408,596&28,634&187,950\\
\midrule
3240, 3234$^{*}$ &2&408,596&408,399&197&248,481\\
\bottomrule
\end{tabular}
\end{center}
\noindent{\small $^{*}$The extra row exchanges five and six. The net gap is the absolute difference of the counts.}

\medskip
Among the six original pairs, the pair with the smallest net gap has the most differing sites. The orientation is fixed throughout. No image is shifted or reflected to improve agreement.

For the extra pair we can see exactly what a count misses. At tick 384 there are 124,339 sites that are holes only for 3240, and 124,142 that are holes only for 3234. The difference of these numbers is the net gap of 197. Their sum is 248,481, over two fifths of the $769^2$ sites in the box.
\clearpage
\section{Reproducing the results}\label{sec:repro}
The directory \texttt{papers/04} in the series repository contains the two proof checks, numerical histories and figure generator. From the project root run
\begin{quote}\small
\verb|python papers/04/reproduce.py|\\
\verb|python papers/04/reproduce.py --full|\\
\verb|python papers/04/reproduce.py --long|
\end{quote}
The first command needs only Python 3.10 or later. It checks the three catalogue counts and the induction of Section~\ref{sec:certificate}. For the catalogue, examine all $8!$ oriented tables from a single hole. In the interval and general edge tests we can require $\phit8=\bdir E$ by the first tick. At a single target above the top row only the top two rows in five columns can vary. Run all $2^{10}$ assignments. A locally empty top can be extended by one hole outside the window. An interval cuts out either a consecutive set of columns or the empty set.

\subsection{Two implementations of the infinite plane}
The sparse update uses the affected sources $U=H_t+Q$. Start with candidate holes $U+\phit8$. Every other site receives its ordinary signal from outside $U$. Remove the destinations of occupied sources in $U$ and the birth sites in $U$. This is the absolute-coordinate form of Paper III, Lemma 2.1.

The second command uses NumPy and simulates full tori. For a comparison to time $T$, the side $2T+3$ separates periodic copies of the initial hole by Paper III, Lemma 2.2. We check the actual hole sets in the sparse and torus implementations at ticks 0 through 28 for all twelve rules. The torus run to 384 uses side 771. It compares all six pairs and checks the stripes, the exact widths and the second-row formula. The third command compiles the prefix calculation of Section~\ref{sec:checks} with a C++17 compiler. The reversed column axis matters. For a target in column $j$, the old site at the same position is in column $j-2$ and the southwest source is in column $j-1$. We compare every stored bit with the plane through tick 32 and with the torus through tick 384, using cutoffs 32 and 384. We then test the conjecture through tick 1536.

\subsection{What the certificate guarantees}
For a known source location and a candidate positive count $d$, the minimum possible count is the number of specified occupied neighbours. The maximum adds the unspecified ones. If the source is known empty or $d$ is outside the interval, it cannot supply the target. An occupied source with interval $[d,d]$ certainly supplies it. The zero-count term uses the same interval test regardless of the central bit.

In this problem these simple bounds decide every required output. The second verification expands all completions and reads the inverse words directly. The induction uses only the orbit through tick eleven and the prescribed partial pictures. In particular the opposite phases and Theorem~\ref{th:width} hold beyond the sampled times.

\subhead{Rebuilding the illustrations}
Run \texttt{python papers/04/figures.py} with ReportLab installed. The five vector figures use fresh finite hole sets computed on the plane. In the interactive companion \texttt{geometry.html}, compare the two pairs at the same tick. The outline for 3234 shows a proved region of disagreement. The outline for 720 shows the conjectured region of agreement.
\clearpage
\section{Open problems}
\subhead{1. Does a common triangle persist?}
Prove or disprove the conjecture for $\mathcal A_t$. If it fails, can two straight boundaries of different slopes still enclose a region of agreement with area proportional to $t^2$? A proof must account for signals crossing the sloping boundary. The prefix argument controls just the vertical side.

\subhead{2. Can one picture replace two?}
For the original pair 720 and 3240, is $\liminf E_t/t^2>0$? Proposition~\ref{prop:two} allows an arbitrarily good match at isolated late ticks. If such a match occurs, the counting argument forces a large separation at the next tick. A single theorem for all six count-two swaps would also need to handle the large cancellations in Section~\ref{sec:checks}.

\subhead{3. Where is the other side of the striped region?}
The lower boundary has a four-column correction. On the upper side the certificate uses $i\ge j+4$. For each column, measure how far the first wrong bit lies above the central band. Is there a sharp asymptotic slope? Does the answer change on exchanging five and six? The tables in Section~\ref{sec:certificate} make no maximality claim at that side.

\subhead{4. How empty is the sea?}
For each of the twelve tables let $\rho_t=|H_t|/(2t+1)^2$. Does $\rho_t$ converge? Even for 3234 and 3240, it remains possible that the two limits exist and coincide. The striped triangle contributes the same leading term to both counts. For the other ten tables, can one prove a positive lower limit by locating other periodic regions, or by counting holes without prescribing their positions?

\subhead{5. What can be changed without moving the stripes?}
Which finite initial sets retain the same alternating phase on a translated triangle? The edge law in Theorem~\ref{th:once} handles arbitrary finite seeds. The interior argument starts with the two special columns of Lemma~\ref{lem:outside}. Two initial holes at variable separation give a first test of how much of that boundary condition is necessary.

\end{document}